\documentclass[10pt]{article}
\usepackage[a4paper,margin=.9in,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,microtype,xcolor}
\definecolor{ink}{RGB}{19,57,85}
\definecolor{sea}{RGB}{0,100,101}
\usepackage[colorlinks=true,allcolors=sea,pdfauthor={Jiahe Ying},
 pdftitle={A half-size threshold for real zeros of rank-two matroid Ehrhart numerators}]{hyperref}
\newtheorem{theorem}{Theorem}

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\ii}{\mathrm i}
\newcommand{\dd}{\mathrm d}
\newcommand{\av}{\mathop{\rm Av}}
\newcommand{\eps}{\varepsilon}

\newcommand{\bino}{\operatorname{Bin}}
\newcommand{\e}{\mathrm e}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\color{ink}A half-size threshold for real zeros of\\[3pt]rank-two matroid Ehrhart numerators\par}
\medskip
{\large Jiahe Ying\par}
\vspace{2pt}
{\small School of Physics, Peking University\par}
\end{center}
\begin{abstract}
Fix a loopless rank-two matroid with at least three parallel classes and multiply every class size by the same integer $k$. We show that the largest class determines a dichotomy for the Ehrhart numerators of both the base and independence polytopes. If no class contains more than half the elements, all zeros are simple and negative for all sufficiently large $k$. If one class contains more than half, there are at least $ck$ simple nonreal conjugate pairs for all sufficiently large $k$, where $c>0$ depends on the original sizes. These pairs can be found at distance of order $1/k$ from the real axis. For spanning-tree polytopes of theta graphs the dividing condition is the triangle inequality on path lengths. The proof combines a sign estimate for binomial tails at integer multiples of $\pi$ with a two-frequency asymptotic near a turning point.
\end{abstract}

\section{Introduction}
For a lattice polytope $P$, write $h^*_P$ for its Ehrhart numerator, defined by
\[
 \sum_{q\ge0}|qP\cap\mathbb Z^n|\,t^q
       =\frac{h^*_P(t)}{(1-t)^{\dim P+1}} .
\]
The base and independence polytopes of a matroid are the convex hulls of the incidence vectors of its bases and independent sets, respectively. Delete loops throughout. A rank-two matroid is specified by its parallel classes. Its bases are the pairs in distinct classes.

Ferroni~\cite[Conjecture 1.3]{Ferroni} conjectured real-rootedness for the Ehrhart numerators of matroid base polytopes. Ferroni, Jochemko and Schr\"oter~\cite{FJS} proved it for rank-two sparse paving matroids. Fu~\cite[Theorem 1.1]{Fu} disproved the conjecture with three classes of sizes $(4,561,600)$ and $(4,a,a+29)$ for all sufficiently large $a$. Fu also proved ultra log-concavity in rank two. Counterexamples for independence polytopes appear in work of Lee, Nistal and Schubr~\cite{Lee,Nistal,Schubr}.

How many zeros can leave the real axis? We consider fixed proportions, allowing every parallel class to grow. In this setting a single inequality separates eventual real-rootedness from a positive proportion of nonreal zeros.

\begin{theorem}\label{main}
Fix positive integers $a_1\le\cdots\le a_s$ with $s\ge3$, and put $A=\sum_i a_i$. Let $M_k$ have rank two and parallel classes of sizes $ka_1,\ldots,ka_s$. For each of its base and independence polytopes the following hold.
\begin{enumerate}\setlength{\itemsep}{2pt}
\item If $2a_s\le A$, all zeros of $h^*$ are simple and negative for all sufficiently large $k$.
\item If $2a_s>A$, there is a constant $c>0$ such that $h^*$ has at least $ck$ distinct simple conjugate pairs of nonreal zeros for all sufficiently large $k$. These pairs can be chosen with imaginary parts of absolute value $\asymp k^{-1}$.
\end{enumerate}
\end{theorem}

The second alternative gives a positive fraction of all zeros since the degree is $O(k)$. Both $c$ and the starting scale may depend on the fixed tuple. For example, the triples $(k,8k,9k)$ and $(k,8k,10k)$ fall on opposite sides of the threshold. The scale qualification is essential for simplicity. At $k=1$ the tuple $(1,1,1,1)$ gives the base numerator $(1+t)^2$ by~\eqref{coeff}.

\begin{corollary}\label{graph}
Let $\Theta(ka,kb,kc)$ consist of three internally disjoint paths of the indicated lengths between two vertices, with $a\le b\le c$. For its spanning-tree polytope the first alternative holds if $c\le a+b$, and the second holds if $c>a+b$.
\end{corollary}
\begin{proof}
The complement of a spanning tree consists of one edge from each of two distinct paths. The lattice reflection $x\mapsto\mathbf 1-x$ thus identifies the polytope with the corresponding rank-two base polytope, as in~\cite{Fu}.
\end{proof}

\section{One formula for the two polytopes}\label{sec:integrals}
Write $b_i=ka_i$, $n=kA$ and $m=n+\delta$, where $\delta=0$ for bases and $\delta=1$ for independent sets. For $0\le b<m$, let $C_j(b,m)$ count $2j$-subsets of an $m$-set meeting a designated $(b+1)$-subset in at least $j+1$ elements. Put
\[
 E_m(t)=\sum_{j\ge0}\binom m{2j}t^j,\qquad C_{b,m}(t)=\sum_{j\ge0} C_j(b,m)t^j.
\]
For either polytope the numerator is
\begin{equation}\label{coeff}
 H(t)=E_m(t)-\sum_{i=1}^s C_{b_i,m}(t).
\end{equation}
For bases this is the connected rank-two formula of~\cite[Proposition 5.1]{FJS}, in the counting form of~\cite[(2.1)--(2.2)]{Fu}. For independence we recall the singleton argument of~\cite{Lee,Schubr}. In the $q$th dilate the nonnegative coordinates have total at most $2q$ and each class sum is at most $q$, by the matroid rank inequalities. Append a singleton class with coordinate $2q-\sum_i x_i$. The resulting point lies in the dilated base polytope exactly when this coordinate is at most $q$. The excluded lattice points have total at most $q-1$ and number $\binom{n+q-1}{n}$. The independence polytope contains $0,e_1,\ldots,e_n$ and the augmented matroid is connected, so both polytopes have dimension $n$. Thus independence adds $t$ to the augmented base numerator, cancelling $C_{1,m}(t)=t$.

For $w>0$ write
\[
 (\mathcal T_m P)(w)=\frac{w^m}{(1+w^2)^{m/2}}P(-w^{-2}),
 \qquad (\mathcal T_m E_m)(w)=\cos\big(m\arctan(1/w)\big).
\]
For $(1+w^2)^{m/2}$ take the analytic branch positive for real $w>0$. The following integrals separate the contribution of a large class from that of a small class. Put $u=R\e^{\ii t}$ with any $R>1$, write $\av$ for integration in $t$ over $[-\pi,\pi]$ divided by $2\pi$, and set
\[
 U=1-w/u,\qquad V=1+wu,\qquad
 I_{L,\eps}(w)=\av
 \frac{U^L V^{m-L}u^{2L-m}}{(1+w^2)^{m/2}}
 \frac{u^\eps}{u+u^{-1}},\qquad \eps\in\{+1,-1\}.
\]
\begin{lemma}\label{ct}
For $L=b+1$ and $D=m-b-1$ we have
\[
 \mathcal T_m C_{b,m}=(-1)^b I_{L,-1},\qquad
 \mathcal T_m(E_m-C_{b,m})=(-1)^D I_{D,+1}.
\]
\end{lemma}
\begin{proof}
Expand $(u+u^{-1})^{-1}=\sum_{r\ge0}(-1)^r u^{-2r-1}$. Select the constant parts of $U,V$ on $h,l$ of their factors, respectively. The average requires $h-l=2r+1-\eps$. Thus $h+l=2j$ is even and $h\ge j+1$ for $\eps=-1$, or $h\ge j$ for $\eps=+1$. In the latter case we count on the complementary $D$-set. The sign with first exponent $L$ is $(-1)^{L-h+r}$, and the power of $w$ is $m-2j$. This gives both assertions, independently of the radius $R>1$.
\end{proof}

\paragraph{The circle of integration.}
When $0<L<m/2$, take
\[
 \lambda=1-2L/m,\qquad R=\sqrt{\frac{1+\lambda}{1-\lambda}},\qquad
 W_\lambda=\frac{\lambda}{\sqrt{1-\lambda^2}} .
\]
The first factor in $I_{L,\eps}$ has modulus $B_\lambda(w,t)^m$, where
\begin{equation}\label{B}
 B_\lambda(w,t)=
 \frac{|U|^{(1-\lambda)/2}|V|^{(1+\lambda)/2}R^{-\lambda}}{\sqrt{1+w^2}} .
\end{equation}
For real $w>0$ this is at most one. Indeed $\log B_\lambda$ is strictly concave in $y=\cos t$ wherever both squared moduli are positive, since these are
$1+w^2/R^2-2wy/R$ and $1+w^2R^2+2wRy$. Its unconstrained maximum is at $y=W_\lambda/w$. There $|U|^2=(1+w^2)/R^2$ and $|V|^2=(1+w^2)R^2$. These identities also hold for the affine expressions in $y$ when the maximum is beyond $1$. Thus for $w<W_\lambda$ there is strict exponential decay. For $w>W_\lambda$ exactly two points of the circle attain equality. This change will govern both parts of the proof.

\section{A sign estimate at the small zeros}\label{sec:bessel}
Near $t=0$ in the polynomial variable, the first few sign tests depend on a binomial tail. For $0<x\le1/2$ define
\[
 Q(z,x)=\sum_{\ell\ge0} \frac{(-1)^\ell z^{2\ell}}{(2\ell)!}
            \Pr\{\bino(2\ell,x)>\ell\}.
\]
\begin{lemma}\label{bessel}
For every integer $j\ge1$ and $0<x\le1/2$,
\[
                    (-1)^j Q(j\pi,x)<x .
\]
\end{lemma}
\begin{proof}
Write $z=j\pi$, $\sigma=(-1)^j$, $h=1-2x$ and $v=2z\sqrt{x(1-x)}=z\sqrt{1-h^2}$.

\emph{Small classes.}
For $x\le1/3$, put $r=x/(1-x)$ and $P_r(t)=(1-r^2)/(1-2r\cos t+r^2)$. The Fourier series $P_r-1=2\sum_{a\ge1}r^a\cos(at)$ gives
\[
 Q(z,x)=\tfrac12\av (P_r(t)-1)\cos(v\cos(t/2)).
\]
Indeed the Fourier coefficient at $a$ of $\cos^{2\ell}(t/2)$ is $4^{-\ell}\binom{2\ell}{\ell+a}$. The Poisson kernel exceeds one for $|t|<\arccos r$, and its integral from zero to $\arccos r$ is $\pi-\arccos r$ by the half-angle substitution. Consequently
\[
 |Q(z,x)|<\tfrac12\av |P_r-1|=\frac{2}{\pi}\arcsin r\le x .
\]
The first inequality is strict since the cosine has modulus less than one almost everywhere. The last follows by convexity as a function of $x$, with equality at $0$ and $1/3$.

\emph{Larger classes.}
Let $x>1/3$. Termwise differentiation of the binomial tail and symmetry at $1/2$ give
\begin{equation}\label{diff}
 Q_x(z,x)=-z\sqrt{\frac{x}{1-x}}J_1(v),\qquad
 Q(z,1/2)=\tfrac12\big(\cos z-J_0(z)\big).
\end{equation}
Here $J_\nu$ is the Bessel function of the first kind. In fact the derivative of the tail for $\ell\ge1$ is $(2\ell)!x^\ell(1-x)^{\ell-1}/(\ell!(\ell-1)!)$. For $t>0$ we use
\begin{equation}\label{est}
 |J_0(t)|\le\sqrt{\frac{2}{\pi t}},\qquad
 \left|\sqrt{\frac{\pi t}{2}}J_\nu(t)-
 \cos\left(t-\frac{\nu\pi}{2}-\frac\pi4\right)\right|
 \le\frac{|4\nu^2-1|}{8t}\quad(\nu=0,1).
\end{equation}
The second estimate follows by taking real parts in the one-term Hankel expansion with the real-argument remainder bound~\cite[Section~10.17(iii)]{DLMF}. For the first, $y=\sqrt t J_0(t)$ satisfies $y''+q y=0$ with $q=1+1/(4t^2)$. Hence $y^2+(y')^2/q$ is increasing and tends to $2/\pi$ by the second estimate and $J'_0=-J_1$.

If $z-v\ge 19/10$, changing variables in~\eqref{diff} gives
\[
 2 Q(z,x)=\int_0^v D(t)J'_0(t)\,\dd t,\qquad
 D(t)=(1-t^2/z^2)^{-1/2}-1 .
\]
In the positive series for $D$, each monomial $t^{2l}$ has $l\ge1$. Thus
$\int_0^v D'(t)t^{-1/2}\,\dd t\le (4/3)D(v)/\sqrt v$ by integrating each term. Integration by parts yields
\[
 |Q(z,x)|\le\frac76\sqrt{\frac2\pi}\frac{1/h-1}{\sqrt v}
       <\frac{1-h}{2}=x ,
\]
since $h^2 v=(v/z)(1+v/z)(z-v)\ge q_0(1+q_0)\,19/10>98/(9\pi)$ with $q_0=\sqrt8/3$.

Finally suppose $z-v<19/10$. On the entire interval $x\le y\le1/2$, put $u=2z\sqrt{y(1-y)}$. Since $q_0 z\le v\le u\le z$, \eqref{diff}--\eqref{est} give
\[
 \begin{split}
 \sigma Q_x(z,y)&\ge
 \sqrt j\left(\cos(z-u-\pi/4)-\frac{3}{8u}\right)>\frac{3\sqrt j}{10},\\
 \sigma J_0(z)&\ge \frac{\sqrt2}{\pi\sqrt j}
        \left(\frac1{\sqrt2}-\frac1{8\pi}\right)>\frac{3}{10\sqrt j}.
 \end{split}
\]
For the first bound use $|z-u-\pi/4|<9/8$, $\cos(9/8)>0.431$ by the alternating Taylor series, and $3/(8q_0\pi)<0.128$. Integrate back from $1/2$. With $\Delta=1/2-x\le1/6$,
\[
 x-\sigma Q(z,x)>
 \frac{3}{20\sqrt j}+\left(\frac{3\sqrt j}{10}-1\right)\Delta
 \ \ge\ \left(\frac3{10}\left(\sqrt j+\frac3{\sqrt j}\right)-1\right)\Delta\ge0 .
\]
The last inequality uses $6\sqrt3>10$.
\end{proof}

\section{When no class exceeds half}\label{balanced}
The sign tests for $H$ will be at $-\tan^2(j\pi/m)$. We first treat the corrections from classes strictly below half, for indices $j$ that grow with $m$.

\begin{lemma}\label{small}
If $b/m\to x\in(0,1/2)$, then $(\mathcal T_m C_{b,m})(w)\to0$ along any sequence $w>0$ with $w/m\to0$.
\end{lemma}
\begin{proof}
In Lemma~\ref{ct} take $L=b+1$, so $\lambda\to1-2x\in(0,1)$. Passing to subsequences, assume $w$ converges in $[0,\infty]$. At a finite limit, \eqref{B} is strictly below one almost everywhere in the limit, including at $w=0$ where it equals $R^{-\lambda}$. The factor $u^{-1}/(u+u^{-1})$ stays bounded, so dominated convergence suffices.

For $w\to\infty$, put $v=1/w$. Up to the sign $(-1)^L$, the first factor in the integral equals
\[
 \frac{(1-vu)^L(1+v/u)^{m-L}}{(1+v^2)^{m/2}}.
\]
Its modulus is at most one and has bounded total variation uniformly in $m$. Indeed the logarithm is concave in $\cos t$ by~\eqref{B}, so there are only a bounded number of monotone pieces. Using the logarithms near $1$, the phase divided by $mv$ is
\[
 \Im\left(\frac{1-\lambda}{2v}\log(1-vu)+
          \frac{1+\lambda}{2v}\log(1+v/u)\right)
       =-\sqrt{1-\lambda^2}\sin t+O(v)
\]
in $C^2$. Outside fixed small intervals about $\pm\pi/2$ the derivative stays away from zero. Integration by parts gives $O((mv)^{-1})$ there, since the remaining amplitude, including the rational factor, is uniformly bounded in variation. As $mv\to\infty$, letting the omitted lengths tend to zero proves the lemma.
\end{proof}

We also need the case of a class of size $b=n/2$. It can occur only once. In this case $m=2b+\delta$, and
\begin{equation}\label{middle}
 2(E_m-C_{b,m})=E_m+P_\delta,\qquad
 P_\delta(t)=\sum_{\ell=0}^b\binom b\ell^2 t^\ell
 \begin{cases}
  1-2\ell/b&\delta=0,\\
  1&\delta=1 .
 \end{cases}
\end{equation}
For $m=2b$, split the set into two equal parts, leaving $\binom b\ell^2$ ties. Adding one distinguished point to a part increases $C_\ell(b-1,m)$ by $\binom b\ell\binom{b-1}{\ell-1}$. For $m=2b+1$ take two $(b+1)$-sets overlapping in one point. Neither has a strict majority exactly when the common point is absent and the two remaining parts tie. This proves~\eqref{middle}, cf.~\cite[(2.4)--(2.6)]{Fu}.

\begin{lemma}\label{edge}
Let $m=2b+\delta$ and $w=w_m>0$ satisfy $w/m\to0$. For $\delta=0$ suppose also that $\liminf mw>0$. Then
$\limsup |(\mathcal T_m P_\delta)(w)|<1$.
\end{lemma}
\begin{proof}
Here use $u=\e^{\ii t}$ on the unit circle. Set
\[
 D=\frac{(w-u^{-1})(w+u)}{1+w^2}
   =\frac{w^2-1+2\ii w\sin t}{1+w^2},\qquad
 B=\frac{(w+u^{-1})(w+u)}{1+w^2}.
\]
Taking constant terms gives
\[
 \mathcal T_m P_0=\av D^{b-1}B,\qquad
 \mathcal T_m P_1=\frac{w}{\sqrt{1+w^2}}\av D^b
\]
with $m=2b$ and $2b+1$, respectively. In the first formula replacing one minus by a plus gives the multiplier $1-2\ell/b$ in~\eqref{middle}. We have $|D|\le1$ and $0\le B\le2$.

Take a subsequence attaining the upper limit and pass further so $w$ has a limit. For a finite positive limit, $|D|$ is strictly below one almost everywhere in the limit. For $w\to\infty$, put $v=1/w$. The phase of $D$ divided by $v$ tends in $C^2$ to $2\sin t$, and $bv\to\infty$. The bounded variation argument of Lemma~\ref{small} applies since $|D|^2=1-4w^2\cos^2 t/(1+w^2)^2$ and $B$ has uniformly bounded first derivative. Both cases give zero.

For $w\to0$ the prefactor suffices when $\delta=1$. When $\delta=0$ the phase of $-D$ divided by $w$ tends in $C^2$ to $-2\sin t$. If $mw\to\infty$ the same argument again gives zero. Otherwise pass further to $mw\to l$ finite and positive. Since $B\to1$ and $(-D)^{b-1}\to\e^{-\ii l\sin t}$ uniformly, the limiting modulus is $|\av \e^{-\ii l\sin t}|<1$ by strictness in the triangle inequality.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}, first part]
Let $d=\lfloor m/2\rfloor$ except that $d=m/2-1$ if $\delta=0$ and $2a_s=A$. This is an upper bound on the degree by~\eqref{coeff}, with cancellation at $m/2$ in the exceptional case. We claim that, for all sufficiently large $k$, the signs of $\mathcal T_m H$ at
\[
 w_j=\cot(j\pi/m),\qquad 0\le j\le d ,
\]
are $(-1)^j$. Use limits for $w_0=\infty$ and for $w_{m/2}=0$ when present. At infinity the value is $H(0)=1$. At zero in the indicated range the leading coefficient is one, since all classes are strictly smaller than $m/2$.

For fixed $j\ge1$, put $z=j\pi$. Then $(\mathcal T_m C_{b_i,m})(w_j)\to Q(z,a_i/A)$. Indeed the fraction of $2\ell$-subsets having the required majority tends to the corresponding binomial probability by sampling a fixed number without replacement. Also $m/w_j\to z$, the normalizing factor tends to one, and the terms are dominated for large $m$ by $(2z)^{2\ell}/(2\ell)!$. The claim follows from Lemma~\ref{bessel} since $\sum_i a_i/A=1$.

If the signs failed infinitely often, a subsequence of failing indices would thus have $j\to\infty$ and $0<w_j\le m/(j\pi)$. Lemma~\ref{small} makes every strictly smaller class correction $o(1)$. The cosine term equals $(-1)^j$. If $2a_s=A$, apply~\eqref{middle} and Lemma~\ref{edge}, noting that $mw_j\ge m\tan(\pi/m)\ge\pi$ for $\delta=0$. The sign is again $(-1)^j$, a contradiction. The $d$ consecutive intervals now supply $d$ distinct negative zeros, proving simplicity and exhausting the degree.
\end{proof}

In particular, if a zero is written as $-\tan^2\theta$ with $0<\theta<\pi/2$, there is exactly one such angle between $j\pi/m$ and $(j+1)\pi/m$ for $0\le j<d$. These angles are therefore asymptotically uniform on $(0,\pi/2)$.

\section{A class larger than half}\label{large}
The cosine in Section~\ref{balanced} now cancels against the majority correction of the largest class. Lemma~\ref{ct} replaces their difference by an integral. We will see two oscillations of comparable exponential scale. The lower frequency gains arbitrarily large relative amplitude near its turning point.

\begin{lemma}\label{saddle}
Let $\lambda=1-2L/m\in(0,1)$ and $w>W_\lambda$. Put
\[
 S=\sqrt{(1-\lambda^2)w^2-\lambda^2},\quad
 \theta=\arccos(W_\lambda/w),\quad
 \psi=\arctan S-\lambda\theta,\quad
 \omega=\partial_w\psi=\frac{S}{w(1+w^2)} .
\]
For $x$ in a compact subset of $\mathbb C$, uniformly on compact subsets of the indicated $(\lambda,w)$ region,
\begin{equation}\label{local}
 \sqrt{\frac{\pi m}{2}} I_{L,\eps}(w+x/m)
 =\frac{w(1+\eps\lambda)}{2\lambda\sqrt S}
 \cos\big(m\psi+\eps\theta-\pi/4+\omega x\big)+o(1).
\end{equation}
In the region $0<w<W_\lambda$, on compact subsets the left side is exponentially small.
\end{lemma}
\begin{proof}
Take the circle specified in Section~\ref{sec:integrals}. The strict gap in~\eqref{B} persists for $w+x/m$ by continuity on compact sets, using $|1+(w+x/m)^2|$ in the modulus. This proves the last statement and localizes the first to neighborhoods of $\pm\theta$. Near these points write the first factor in the integral as $\exp(m\Phi)$ with
\[
 \Phi=\tfrac{1-\lambda}{2}\log U+\tfrac{1+\lambda}{2}\log V
             -\lambda\log u-\tfrac12\log(1+w^2).
\]
The powers in the integrand are integral apart from the normalization. We choose logarithms locally with conjugate values at the two points. Differentiating with $u=R\e^{\ii t}$ yields
\[
 \Phi_t=\ii\frac{(1-\lambda)wu^2/2-\lambda u+(1+\lambda)w/2}{(u-w)(1+wu)}.
\]
At $t=\theta$ we have
\[
 u=\frac{\lambda+\ii S}{(1-\lambda)w},\qquad
 U=\frac{1+\ii S}{1+\lambda},\qquad V=\frac{1+\ii S}{1-\lambda}.
\]
Consequently $\Phi=\ii\psi$, $\Phi_t=0$, $\Phi_w=\ii\omega$, and
\[
 h=-\Phi_{tt}=\frac{(1-\lambda^2)\ii S}{(1+\ii S)^2},\qquad
 \Re h>0,\qquad
 \frac{u^\eps}{(u+u^{-1})\sqrt h}
   =\frac{w(1+\eps\lambda)}{2\lambda\sqrt S}\e^{\ii(\eps\theta-\pi/4)} .
\]
Here the square root has positive real part. The data at $-\theta$ are conjugate for real $w$.

For clarity, under the complex displacement the exponential acquires the factor
$\exp(x\Phi_w+O(m^{-1}))$ uniformly in the two neighborhoods. In the first, set $t=\theta+y/\sqrt m$ and remove $\exp(\ii m\psi)$. For bounded $y$ the new exponential differs from $\exp(-hy^2/2+\ii\omega x)$ by $o(1)$ uniformly. Throughout a sufficiently small fixed neighborhood it is bounded by $C\e^{-c y^2}$, since $\Re h$ is bounded away from zero on the compact parameter set. Gaussian integration thus gives the contribution
\[
 \frac{\e^{\ii(m\psi+\omega x)}}{\sqrt{2\pi m}}\,
 \frac{u^\eps}{(u+u^{-1})\sqrt h}\bigg|_{t=\theta}+o(m^{-1/2}).
\]
At $-\theta$ the two phase signs reverse, with the same $x$ even for complex $x$. Summing proves~\eqref{local}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}, second part]
Let $b=b_s$, $a=b_{s-1}$, and let $l$ be the multiplicity of $a$. The two smallest distinct limiting turning points in the representation of Lemma~\ref{ct} come from
\[
 L_1=m-b-1,\quad \eps_1=+1,\qquad L_2=a+1,\quad \eps_2=-1.
\]
Indeed $\lambda_i=1-2L_i/m$ have limits
\[
 \lambda_1^*=2a_s/A-1,\qquad \lambda_2^*=1-2a_{s-1}/A,\qquad
 0<\lambda_1^*<\lambda_2^*<1 .
\]
The strict middle inequality uses the presence of at least one further class. All $l$ terms from the second largest size have identical signs and integrals. Choose a closed interval $J$ of positive length just to the right of $W_{\lambda_2^*}$ and below the turning points of all remaining sizes, if any.

Use indices $1,2$ on the quantities in Lemma~\ref{saddle} with the actual $\lambda_i$ at scale $k$. Let
\[
 A_1=\frac{w(1+\lambda_1)}{2\lambda_1\sqrt{S_1}},\qquad
 A_2=\frac{lw(1-\lambda_2)}{2\lambda_2\sqrt{S_2}},\qquad
 r=A_2/A_1,\quad q=\omega_2/\omega_1 .
\]
Absorb the signs of Lemma~\ref{ct} into constants $\gamma_i\in\{0,\pi\}$ so that, with $\phi_i=m\psi_i+\eps_i\theta_i-\pi/4+\gamma_i$,
\begin{equation}\label{waves}
 \sqrt{\frac{\pi m}{2}}(\mathcal T_m H)(w+x/m)=
 A_1\cos(\phi_1+\omega_1 x)-A_2\cos(\phi_2+\omega_2 x)+o(1).
\end{equation}
The approximation is uniform for $w\in J$ and bounded complex $x$. The crucial observation is that in the limiting parameters, as $w$ decreases to $W_{\lambda_2^*}$,
\[
 r\longrightarrow\infty,\qquad q\longrightarrow0,\qquad q\log(2r)\longrightarrow0.
\]
Indeed $S_1$ has a positive limit, $S_2$ tends to zero, $r$ is proportional to $\sqrt{S_1/S_2}$ and $q=S_2/S_1$.

Take as centers the real $w\in J$ at which $\phi_2(w)\in2\pi\mathbb Z$. At such a center let $\alpha\in[-\pi,\pi]$ represent $\phi_1$ modulo $2\pi$, and write
\[
 y=\log(2r),\qquad x=(\ii y+z-\alpha)/\omega_1,\qquad |z|\le 1/2 .
\]
Dividing the right side of~\eqref{waves} by $A_2$ now gives
\begin{equation}\label{model}
 \e^{-\ii z}+\frac{\e^{\ii z}}{4r^2}
    -\cos\big(q(\ii y+z-\alpha)\big)+o(1).
\end{equation}
The first three terms approach $\e^{-\ii z}-1$ uniformly in $\alpha,z$ as the limiting turning point is approached from above. Let $\mu>0$ be the minimum modulus of $\e^{-\ii z}-1$ on $|z|=1/2$. Choose $J$ sufficiently close to the turning point, still a fixed positive distance from it, so that the limiting difference is less than $\mu/3$ and $y>1$. These inequalities persist with difference less than $\mu/2$ for all large $k$. On this fixed $J$ the substitutions use a bounded set of $x$ and $A_2$ is bounded below. Thus the remaining error is less than $\mu/3$ for all large $k$. Rouch\'e's theorem gives exactly one zero, counted with multiplicity, in each disk
\begin{equation}\label{disk}
 w+\frac{\ii y-\alpha+\{z:|z|\le 1/2\}}{m\omega_1}.
\end{equation}

These disks lie in the first quadrant. Also $\phi_2'=m\omega_2+O(1)$ uniformly on $J$, with $\omega_2$ bounded below by a positive constant there for large $k$. Hence there are at least $c_0m$ centers for some $c_0>0$. To see disjointness, impose when choosing $J$ that $\sup_J\omega_2<\tfrac14\inf_J\omega_1$, possible for all large $k$ by the limiting behavior. Successive centers have separation at least $2\pi/(m\sup_J\omega_2+O(1))$. The horizontal extent of each disk from its real parameter $w$ is at most $(\pi+1/2)/(m\inf_J\omega_1)$, less than half this separation. Finally $v\mapsto-v^{-2}$ is injective with nonzero derivative on the first quadrant and takes it into the upper half-plane. The prefactor in $\mathcal T_m$ never vanishes there near $J$. In~\eqref{disk}, $y>1$ and $y,\omega_1,1/\omega_1$ are bounded on $J$. Thus $\Im v\asymp 1/m$ there. As $\Im(-v^{-2})=2\Re v\,\Im v/|v|^4$, the claimed zeros of $H$ and their conjugates have the asserted distances from the real axis.
\end{proof}

The two regimes meet at an exact cancellation. Below half, the cosine from $E_m$ controls the signs away from the origin. At half, half of that cosine survives. Above half, only the class integrals remain. Close to the second turning point the slower oscillation is large enough to force zeros off the real line even when the faster oscillation has arbitrary phase.

\section{A finite example}\label{example}
For the three sizes $(c,a,b)=(24,4800,5136)$, both numerators already have at least two simple nonreal conjugate pairs. We give a reproducible integer certificate, independent of the asymptotic proof. Write $p=c-1+\delta$, $d=a+p=m-b-1$, $\beta=m-2d$ and $G(u)=u^dH(1/u)$. The table gives disks of center $(X+\ii Y)/10^9$ and radius $10^{-8}$, each containing one simple zero of $G$. The last column is a lower bound for the ratio in~\eqref{certificate}.
\[
\begin{array}{crrrr}
\toprule
 \delta &d&X&Y&\text{bound}\\ \midrule
 0&4823&-1310307&3371&17\\
 0&4823&-1449311&4408&16\\
 1&4824&-1350723&12022&28\\
 1&4824&-1523722&1238&11\\ \bottomrule
\end{array}
\]
For $0\le j\le d$, define
\[
 T_j=\sum_{r=0}^{\min(p-1,j)}
 \binom{d-r}{j-r}
 \binom{d+\beta+r-\mathbf 1_{\{r>0\}}}{j+\beta+r}.
\]
Then $[u^j]G=T_j-C_{d-j}(c,m)$. Indeed, choosing complementary sets of sizes $d$ and $b+1$ in~\eqref{coeff} leaves the ties, giving the term $r=0$. Telescope from $C_{a,m}$ to $C_{d-1,m}$ using
$C_i(s,m)-C_i(s-1,m)=\binom si\binom{m-s-1}{i-1}$ for $i\ge1$ by adding one point. This gives the other terms. There are no terms of $H$ above $d$, since a $2i$-subset with $i>d$ must have a strict majority in the $(b+1)$-set and $a,c<d$. The leading coefficient is $\binom{d+\beta}d$.

Take $K=365$, $Q=10^9$, $S=|X|+Y+10$. Up to index $K$ the coefficients are exactly $T_j$, and thereafter they lie in $[0,T_j]$ by Ehrhart nonnegativity. Form the Gaussian integers $D_l$ by expanding
\[
 \sum_{l=0}^K D_l z^l=\sum_{j=0}^K T_j Q^{K-j}(X+\ii Y+10z)^j.
\]
For each row $2(d-K)^2 S\le (K-p+2)(K+\beta+1)Q$. Thus beyond $K$ the successive ratios of each binomial product times $(S/Q)^j$ are at most $1/2$. The omitted tail after multiplying by $Q^K$ has modulus at most $T_K S^K$ on $|z|=1$. The table is obtained by rounding down
\begin{equation}\label{certificate}
 \frac{\max(|\Re D_1|,|\Im D_1|)}
 {T_K S^K+\sum_{l\ne1}(|\Re D_l|+|\Im D_l|)}.
\end{equation}
Thus the linear term dominates. Rouch\'e's theorem applies to $Q^K G((X+\ii Y+10z)/Q)$ on the unit disk. The two disks for each polynomial are disjoint and lie above the real axis. Inversion and conjugation give the claimed pairs for $H$.

\paragraph{Computations and AI use.}
OpenAI models developed the arguments, drafted this paper and wrote the verification code under human direction. Only the numerical certificate in Section~\ref{example} uses computation. Theorem~\ref{main} and Corollary~\ref{graph} do not depend on it. No formal verification or independent human peer review is claimed.

\end{document}